\documentclass[10pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[a5paper,inner=16mm,outer=16mm,top=18mm,bottom=18mm,headheight=12pt,headsep=5mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Ob}{\mathcal C}
\newcommand{\gr}{\mathcal G}
\newcommand{\tup}{\mathbf u}
\newcommand{\tdn}{\mathbf v}
\newcommand{\vac}{\varnothing}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.08em #1}}
\title[Blocks of cyclotomic oriented Brauer categories]{Blocks of cyclotomic oriented Brauer categories and their walled Brauer algebras}
\date{27 December 2026 \quad AI-generated research draft}
\begin{document}
\begin{abstract}
We prove that signed box multiplicities classify the blocks of the
cyclotomic oriented Brauer category over a splitting field. This
gives a converse to the linkage principle of Gao, Rui and Song.
At fixed bidegree a finite graph describes the blocks. Its edges
are given by separate residue multisets and ordinary walled
Brauer balance for integral lifts of a charge difference. We
prove a factorization over disjoint sets of residue cosets and
use a deformation of all roots to determine the graph. We give
explicit bounds on the ranks needed to witness linkage, describe
descent to arbitrary fields and characterize complete reducibility.
\end{abstract}
\maketitle
\enlargethispage{3pt}

\section{Introduction}

Gao, Rui and Song \cite{GRS} stratify the module category of a
cyclotomic oriented Brauer category by pairs of degenerate
cyclotomic Hecke algebras. Their Corollary 3.19 requires two
simple modules in one block to have equal total weight. We
prove sufficiency, including in positive characteristic. We also
prove the necessity of the complete reducibility conditions
suggested after their Corollary 3.17.

At a fixed object there is a further constraint. A path between
labels may need more strands than the object allows. For the
ordinary walled Brauer algebra, Cox, De Visscher, Doty and Martin
\cite{CDDM} proved a balance criterion in characteristic zero
and an affine linkage principle in positive characteristic. Tange
\cite{Ta} obtains decomposition numbers under hook-length bounds
through a rational Schur functor. Our finite graph keeps track
of the allowed bidegrees throughout the path.

Let $k$ be algebraically closed of characteristic $p\geq 0$, let $\ell\geq 1$, and fix $\tup,\tdn\in k^\ell$. We write $\Ob=\mathcal{OB}(\tup,\tdn)$ with $\tdn=\mathbf u'$ in \cite{GRS}. For $r,s\geq0$, set
\[
 B_{r,s}=\End_{\Ob}(\uparrow^r\downarrow^s).
\]
Thus $r$ counts upward strands. Our convention at level one gives loop value $u_1-v_1$. We use the degenerate cyclotomic category throughout.

A label $\lambda=(\lambda^+,\lambda^-)$ consists of two $\ell$-multipartitions. Its bidegree is $(|\lambda^+|,|\lambda^-|)$. The content of the box in row $a$ and column $b$ is $c=b-a$. Define integer multiplicities $P_i(\lambda)$ and $M_i(\lambda)$ by counting boxes of the respective types
\[
 u_j+c=i\quad\text{in }\lambda^+_j,\qquad
 v_j-c=i\quad\text{in }\lambda^-_j\qquad(i\in k).
\]
Put $w(\lambda)=P(\lambda)-M(\lambda)\in\Z^{(k)}$. Only the box residues are evaluated in $k$. In particular, multiplicities are never reduced modulo $p$.

Let $\gr_{r,s}$ have as vertices all labels of bidegrees
\[
 (r-t,s-t),\qquad 0\leq t\leq\min(r,s).
\]
There are two kinds of undirected edges.
\begin{itemize}
\item[\rm(H)] Connect $\lambda$ and $\mu$ if $P(\lambda)=P(\mu)$ and $M(\lambda)=M(\mu)$.
\item[\rm(B)] Fix indices $j,h$ and an integer $d$ with $d\,1_k=u_j-v_h$. Keep all components except $\lambda^+_j,\lambda^-_h$ unchanged. Write $(\alpha,\beta)$ for this pair and $(\alpha',\beta')$ for its replacement. Connect the two labels if
\begin{equation}\label{eq:bal}
 C_d(\alpha,\beta)=C_d(\alpha',\beta'),\qquad
 C_d(\alpha,\beta)=
 \sum_{x\in\alpha}[d+c(x)]-\sum_{y\in\beta}[-c(y)].
\end{equation}
Here $[n]$ denotes the $n$th basis vector of $\Z^{(\Z)}$.
\end{itemize}
Equation \eqref{eq:bal} is an equality before reduction. For a nontrivial change it suffices to test $|d|\leq r+s-2$. Indeed, diagonal counts determine a partition, since a diagonal is filled from its first possible box. A nonzero change on one side forces a matching changed diagonal on the other, whence $d=-c(x)-c(y)$ for two boxes.

To associate a vertex to a simple, use its least nonzero bidegree in the finite category of words of the indicated sizes. The two Hecke central characters at this bidegree give $P,M$. Any label with those characters may be used. Section~\ref{sec:pre} gives the precise convention, including when the empty label has zero image at the largest word.

\begin{thm}\label{thm:fin}
The blocks of $B_{r,s}$ are in bijection with the connected components of $\gr_{r,s}$. Two simples lie in one block exactly when their representative vertices are connected in this finite graph.
\end{thm}

For a module category we use \emph{block} to mean an indecomposable direct factor, detected by a primitive idempotent in the centre of the category. The statement for the full category concerns this decomposition. It makes no assertion about finite chains of extensions between simple modules.

\begin{thm}\label{thm:cat}
Two simples with representatives $\lambda,\mu$ in the category of locally finite-dimensional $\Ob$-modules lie in the same block exactly when $w(\lambda)=w(\mu)$. The same holds for the category of all modules. Complete reducibility holds exactly when $p=0$ and the $2\ell$ entries of $(\tup,\tdn)$ lie in pairwise distinct cosets modulo $\Z1_k$.
\end{thm}

With the full root lattice, the total weight in \cite[(3.28)]{GRS} is the constant $\omega_{\tup}-\omega_{\tdn}$ minus $\sum_i w_i\alpha_i$. For a finite residue cycle, keeping the formal root lattice retains the coefficient of the null root. Our upward and downward counts are written in the reverse order to \cite[(2.22)]{GRS}.

Theorems~\ref{thm:fin} and \ref{thm:cat} extend unchanged to
fields containing all the roots. Section~\ref{sec:descentfields}
gives the orbit rule when the polynomials do not split.
Proposition~\ref{prop:bound} gives an explicit bidegree in
which the full-category test can be witnessed for bounded input
labels.

The proof of Theorem~\ref{thm:fin} uses the principle of Thiel \cite[Theorems 1.1 and 1.4]{Thiel} that a flat family over a normal base can be studied through its divisors. The main representation-theoretic point is the calculation when precisely one upward and one downward charge have integral difference. The isomorphism of Brundan, Savage and Webster \cite{BSW} permits us to separate these two charges while retaining the prescribed number of strands. For Theorem~\ref{thm:cat}, binary matrices control the components in characteristic zero. In positive characteristic a common sequence of $p$-hook additions makes any chosen residue simultaneously addable.

\section{Preliminaries and finite truncations}\label{sec:pre}

\subsection{The category and its Hecke quotients}
We recall the convention of \cite[\S2]{GRS}. Start with the oriented Brauer category generated by an object $\uparrow$, its dual $\downarrow$ and the symmetric crossing. Adjoin a dot $x$ on $\uparrow$, with relation
\[
 x_2s_1=s_1x_1+1
\]
on two upward strands, numbered from the left. The down dot is its mate. Put
\[
 f(z)=\prod_j(z-u_j),\qquad g(z)=\prod_h(z-v_h),\qquad
 \frac{g(z)}{f(z)}=1+\sum_{n\geq 1}\delta_n z^{-n}.
\]
Pass to the quotient by the right tensor ideal generated by $f(x)$ on the first upward strand and the relations evaluating a clockwise bubble with $m$ dots as $\delta_{m+1}$. The presentation includes the usual relation making the mixed crossing invertible. See \cite[(2.2)--(2.18)]{GRS} for the diagrammatic presentation. We allow the same formulas over the integral domains used below.

Let $\Ob_{r,s}$ be the full subcategory on all words of the bidegrees used in $\gr_{r,s}$. Let $A$ be its category algebra and $e_W$ the identity of a word. Words of a fixed bidegree are isomorphic by crossings. Set $W_{a,b}=\uparrow^a\downarrow^b$. The quotient of its endomorphism algebra by the ideal of maps through sums of shorter words is
\begin{equation}\label{eq:stratum}
 H_{a,b}=H_a(\tup)\otimes H_b(-\tdn).
\end{equation}
Here $H_a(\tup)$ is the degenerate affine Hecke algebra with first polynomial generator satisfying $f$, with normalization $L_{j+1}=s_jL_js_j+s_j$. On the downward side we take the negative of the dot as Hecke generator. To see that the order of the orientations does not matter, bend one strand of the upward dot relation. Sliding a dot through a mixed crossing introduces a cup--cap term, which vanishes in the through quotient. Hence one may read each orientation separately at the cyclotomic boundary. Bending both strands reverses the sign of the Jucys--Murphy increment. Thus the two multisets of dot eigenvalues are precisely $P,M$.

We state the basis facts used here to specify their integral content. By \cite[Theorem 1.5]{BCNR}, a basis consists of oriented matchings with $0,\dots,\ell-1$ dots on each strand, put at the outward boundary. One may also order the diagrams as a cap part, a through part and a cup part, putting the dots of the through strands on the middle part \cite[Proposition 2.8 and Lemma 2.9]{GRS}. The products in this order have the indicated matching as leading term, with all correction terms from sliding dots past crossings of smaller dot degree. Consequently this change of basis is integral. The products with a shorter middle word span the ideal above, and the remaining through part gives \eqref{eq:stratum} by \cite[Lemma 2.12]{GRS}. To see the assertions over a domain from the field computation, take the span of the indicated subset of the product basis. It is saturated, contains every map through shorter words after passage to the fraction field, and each of its basis elements already factors through a shorter word over the domain. The Hecke relations in the quotient follow over the fraction field and hence over the domain by freeness. The through generators span by dot sliding and the two ranks agree by the Hecke basis theorem. All these bases commute with the specializations used below.

\subsection{Simples and blocks}
We use covariant modules. For a simple module $L$ let $W=W_{a,b}$ be a shortest word where it is nonzero. This bidegree is unique, since morphisms preserve the difference of the two counts. Then $L(W)$ is simple over \eqref{eq:stratum}. In fact any nonzero vector there generates $L$, and the part of its generated module at $W$ is generated by endomorphisms of $W$. Conversely, after quotienting the category algebra by shorter objects, write $D$ for the quotient and $e=e_W$. For a simple $H_{a,b}$-module $S$, form $De\otimes_{eDe} S$. Its part at $e$ is $S$ and generates. Every proper submodule vanishes there, so the sum of all proper submodules is proper and gives a unique simple quotient. This proves the parametrization, also for the full category with local units.

By Brundan's centre theorem and its description of central characters \cite[Theorem 1 and Lemma 4.2]{Bru}, the blocks of $H_{a,b}$ over an algebraically closed field are indexed by the pairs $(P,M)$ realized by multipartitions of the indicated sizes. Indeed the elementary symmetric functions recover each multiset, and tensor products of finite-dimensional commutative local algebras with residue field $k$ are local. In particular every vertex occurs as a representative of some simple of the truncation. A central idempotent of $A$ maps at $W$ to a central idempotent of $H_{a,b}$, and acts on $L$ by the scalar it has on $S$. Thus a block of a Hecke quotient cannot be split by a central idempotent of $A$. This proves linkage along the edges (H).

\begin{lem}\label{lem:corner}
Restriction from $\Ob_{r,s}$ to $W_{r,s}$ induces an isomorphism of centres. The simple modules of $B_{r,s}$ are the nonzero evaluations at $W_{r,s}$ of the simple modules of $\Ob_{r,s}$, without repetition.
\end{lem}

\begin{proof}
Put $X=W_{r,s}$. Every nonempty shorter word is a retract of $X$. Insert a cup beside one of its strands and then use a cap with the original strand, applying the snake identity. Iterate and reorder by crossings. An element $z\in Z(\End X)$ therefore acts naturally on the nonempty words by $\pi z\iota$ for a retraction $\pi\iota=1$. Commuting $z$ past $\iota'\phi\pi$ proves naturality for every $\phi$ and independence of choices.

Only $r=s>0$ requires an extension to the empty word. Put $U=\Hom(\vac,X)$, $V=\Hom(X,\vac)$. Both are nonzero. Composition $U\otimes V\to\End X$ is injective since products of basis elements are distinct normally ordered diagrams with no through strands. For all $u\in U,v\in V$ centrality gives
\[
 (zu)\otimes v=u\otimes(vz).
\]
Fixing a nonzero $v$ and applying a functional taking it to $1$ shows $zu=c u$ for one scalar $c$. Fixing a nonzero $u$ gives $vz=cv$. The scalar $c$ gives the unique extension to $\vac$, with naturality at all other words following by retraction. The case $X=\vac$ is tautological. The assertion about simples follows by the same induction and unique-quotient argument as above, now with $e=e_X$ before taking any quotient.
\end{proof}

In particular the graph retains the empty vertex even when its simple has zero evaluation. A nonzero block idempotent always survives by Lemma~\ref{lem:corner}.

\begin{cor}\label{cor:empty}
All simples of the truncation survive at $W_{r,s}$ except for
the simple with shortest word $\vac$ when $r=s>0$ and $f=g$.
\end{cor}
\begin{proof}
Retractions prove the assertion for a nonempty shortest word.
If $f\ne g$, at least one of $\delta_1,\ldots,\delta_\ell$ is
nonzero, by comparing the coefficients of $g-f$. A dotted
cup followed by a cap, rescaled by the inverse of the resulting
scalar, exhibits $\vac$ as a retract of $W_{1,1}$ up to ordering.
If $f=g$, all moments vanish. The functor to vector spaces
sending $\vac$ to $k$ and both generating objects to zero
satisfies the affine identities and kills the cyclotomic ideal.
Indeed its value on each positive word is zero and the only
scalar evaluations to check at $\vac$ are the zero moments.
It is simple and has shortest word $\vac$, proving the exception.
\end{proof}

\begin{lem}\label{lem:separate}
The signed vector $w$ is constant on each block of $\Ob_{r,s}$ and of $\Ob$. If the upward and downward charge sets have disjoint images modulo $\Z1_k$, the finite blocks are exactly the classes (H).
\end{lem}
\begin{proof}
Split each word into simultaneous generalized eigenspaces for the commuting dots, using the corresponding polynomial idempotents in its finite-dimensional endomorphism algebra. Assign an upward dot of eigenvalue $i$ degree $[i]$ and a downward one degree $-[i]$ in $\Z^{(k)}$. The crossing of two upward strands intertwines the sum and product of their dots by the affine relation. It therefore preserves their unordered multiset of generalized eigenvalues, including in characteristic two. Cups and caps pair equal eigenvalues by the mate relation. This also handles the mixed crossing built by bending strands, its inverse, and the downward crossing. Unaffected dots commute through each elementary diagram. Thus the projector onto a fixed total degree is natural. On a shortest word of a simple its degree is $P-M$ by \eqref{eq:stratum}. This gives the first assertion. In the disjoint case $P-M$ determines both nonnegative vectors separately, so (H) gives the converse.
\end{proof}

\section{A single integral difference}\label{sec:single}

For the single-pair calculation the field is algebraically closed of characteristic zero. Assume that among all $2\ell$ entries precisely two belong to a common coset, one upward charge $u_j$ and one downward charge $v_h$. Thus $u_j-v_h=d\in\Z$. We call these two entries the selected pair and put the remaining entries in two lists $\tup_0,\tdn_0$. Write $\Ob_1$ for the category of the pair, $\Ob_0$ for that of the remaining lists. If $\ell=1$, the latter factor is omitted.

\begin{lem}\label{lem:one}
The finite truncations of $\Ob_1$ have blocks given by equality of $C_d$.
\end{lem}
\begin{proof}
At level one the category is the ordinary oriented Brauer category with loop value $d$, by the basis theorem or \cite[\S2.3]{GRS}. The usual bipartition labels on evaluation agree with the shortest-word labels. Indeed at the shortest word they are the Specht labels of the through quotient, and localization at a shorter nonempty word is the corner construction by a cup and cap of \cite[\S\S2--3]{CDDM}. Concretely, the retraction onto the word with one pair deleted induces the smaller symmetric-group quotient at the bottom of the same chain. The localization formula for simple modules in \cite[\S3]{CDDM} thus identifies the labels, including when the smaller word has just one orientation.

For nonzero evaluations the assertion now follows from \cite[Corollary 7.7 and Lemma 8.1, (24)]{CDDM}. To translate balance, remove the componentwise intersection of the two bipartitions. In each partition a diagonal is an initial segment, so the two residual diagrams on the same side have disjoint sets of contents. Therefore equality in \eqref{eq:bal} matches the excess boxes of either bipartition in pairs across its own two sides, with content sum $-d$. This is precisely $d$-balance.

For $d\ne0$ the empty word is also a retract, by closing a loop and dividing by $d$. When $d=0$ and the largest bidegree is $(a,a)$ with $a>0$, the empty label is linked to $((1),(1))$. The endomorphism ring at $(1,1)$ is the dual number algebra, and the nonzero cup from $\vac$ forces every central idempotent to have the same scalar there and at $\vac$. Both labels have $C_0=0$, and $((1),(1))$ survives at $(a,a)$. This proves the assertion also for this case. The truncation containing only $\vac$ is immediate.
\end{proof}

\subsection{Factorization by cosets}
We first give a more general separation result. In the next
lemma the characteristic may be arbitrary. Partition the union
of the charge cosets into two disjoint sets $I_1,I_0$, each a
union of whole cosets. Assume that $I_j$ contains $\ell_j>0$
upward and $\ell_j$ downward charges, counted with multiplicity.
Use $\Ob_j$ for the category of these lists. The selected-pair
case above corresponds to $\ell_1=1$.

Write $\widehat{\Ob}$ for the category whose objects are words with the simultaneous dot idempotents split, one object per choice of eigenvalues. Morphism spaces are the corresponding corners. Each original word is a finite direct sum of these objects in the additive envelope. This operation preserves the module category and its central idempotents. Use the same convention for $\Ob_1,\Ob_0$. The tensor product of linear categories below has pairs of objects and tensor products of Hom spaces.

We allow every sequence of colours in $I_1\cup I_0$ for the full category and in $I_j$ for factor $j$. A sequence whose simultaneous idempotent vanishes gives a zero object. Retaining these objects lets us erase colours on every word without affecting modules or centres.

\begin{lem}\label{lem:erase}
There is an equivalence
\[
 \widehat{\Ob}\longrightarrow
 \widehat{\Ob}_1\otimes\widehat{\Ob}_0
\]
sending a coloured word to its two subwords, according to the two sets of residue cosets. On a finite truncation it induces an equivalence onto the full subcategory of pairs whose sum of bidegrees is allowed in that truncation.
\end{lem}
\begin{proof}
We detail the input from \cite{BSW}. For monic polynomials $f,g$ of equal degree, their degenerate Heisenberg generalized cyclotomic quotient of central charge zero, with base algebra the field, is the category above in the convention with words read from the other end. Indeed, reflecting diagrams left to right turns the right ideal into the left ideal in \cite[(5.21)]{BSW}. The affine relation becomes $x_1s_1=s_1x_2+1$, equivalently $s_1x_1=x_2s_1+1$ since $s_1^2=1$. The clockwise bubble becomes the oppositely oriented bubble and its coefficients are those of $g/f$ by \cite[(5.17)--(5.21)]{BSW}. The first $\ell$ moments suffice there, since the polynomial $f$ on the upward leg of the bubble gives the order-$\ell$ recurrence for all later moments. The reflected mixed crossing is invertible by \cite[(3.9)]{BSW} at central charge zero. In particular reflection reverses word order without changing the dot labels.

By \cite[Theorem 5.19 and (5.29)]{BSW}, after the spectral splitting the morphism spaces identify with those of the generalized cyclotomic quotient of the type $A$ Kac--Moody $2$-category. Its quiver is the union of the charge cosets with arrows $i\to i+1$. At each vertex the two cyclotomic polynomials are powers of the dot variable of degrees the multiplicities of that root in $f,g$. The isomorphism identifies the word idempotents, so both the number and the orientation of letters are retained. We apply the same result separately to the two smaller lists. In particular only colours in the indicated unions can occur.

In this presentation send a diagram to the pair obtained by erasing, in turn, the strands belonging to the other set of cosets. Region weights project to the respective components. Here are the checks that this gives a linear functor. We use the presentation by upward crossings and dots, one adjunction and the inversion relations in \cite[(3.45)--(3.48), (3.56)--(3.58)]{BSW}. Generators in one set act in its own factor. An upward crossing between the two sets is sent to the identity. For these colours the mixed dot relation has no correction and the square of the crossing is the identity. In a braid involving both sets, any potential correction requires equal outer colours and an adjacent middle colour, which is impossible across components. Erasing yields the same diagram on both sides. The adjunction relations hold separately. A mixed sideways crossing between sets, being the mate of an interchange, erases to the identity by the snake relations. The inversion matrix for equal colours is the one in that factor because its size depends only on the corresponding coroot pairing. Thus its inverse is sent to the inverse there. The signs for bubbles may be chosen componentwise as in \cite[\S3.3]{BSW}, using product representatives of the root lattice cosets. The cyclotomic dot and bubble relations \cite[(5.7)]{BSW} are exactly the corresponding relations for that factor. This proves well-definedness.

Any pair of diagrams between the two subwords can be placed side by side, with the other colours acting as identities as needed. Their boundary order can be changed to the required shuffles by crossings between components. These crossings in either orientation erase to identities. This lifts every pure tensor of diagrams and proves fullness. Only the endpoints have to belong to a full truncation, so the same proof works after truncation. Every allowed pair of words is reached by concatenation.

To prove faithfulness, fix two uncoloured words $X,Y$.
Sum the dimensions of the source morphism spaces over all
colourings of the two words. This is $\dim\Hom_{\Ob}(X,Y)$,
since the simultaneous idempotents are orthogonal and sum to
the identity at each word. In the target first assign each
boundary point to group $1$ or $0$, and then sum over colours
within the two groups. For a fixed assignment the resulting
dimension is
\[
 \dim\Hom_{\Ob_1}(X_1,Y_1)\ \dim\Hom_{\Ob_0}(X_0,Y_0),
\]
where the subscript denotes the corresponding subword.
The comparison includes zero spectral objects. Since the
diagram functor preserves identity morphisms, a zero source
has zero image.
Only finitely many terms of either sum are nonzero.

By the basis theorem, a matching counted in this product is an
oriented matching on the original boundary with its strings
assigned to the two groups consistently with their endpoints.
Conversely every assignment to the strings determines the
boundary assignment and the two matchings. If the matching has
$m$ strings, its total contribution after summing over assignments is
\[
 \sum_{d=0}^m\binom md\ell_1^d\ell_0^{m-d}
       =\ell^m .
\]
This is the contribution of the very same matching on the
source side. The sums also agree when no matching exists.
Every map being compared is surjective, so equality of the
totals proves injectivity in each coloured corner.
\end{proof}

The argument iterates for any partition into groups with
equal numbers of upward and downward charges in each.
We now return to characteristic zero and the selected pair.

\begin{prop}\label{prop:single}
Under the assumptions of this section the blocks of $\Ob_{r,s}$ are exactly the classes with fixed unselected partitions and fixed $C_d$ on the selected pair.
\end{prop}
\begin{proof}
Lemma~\ref{lem:separate} proves necessity. On each unselected coset the signed vector gives the individual diagonal counts and hence its partition. On the selected coset it gives \eqref{eq:bal} translated by $v_h$.

For the converse we may assume $\ell>1$. Fix the unselected partitions of bidegree $(a,b)$ and the corresponding simple $T$ of $\widehat{\Ob}_0$. This simple exists and has the prescribed shortest-word character. In characteristic zero with distinct charge cosets on each side every label is uniquely determined by the two multisets. Fix a shortest coloured word $Y$ with $T(Y)\ne0$.

Take the target category of Lemma~\ref{lem:erase} in the prescribed truncation. For a simple $S$ of the selected truncation $\widehat{\Ob}_{1,r-a,s-b}$ consider the representation on pairs defined by
\[
 (X,Z)\longmapsto S(X)\otimes T(Z).
\]
Here we first extend $S$ to the simple of the full selected category of the same shortest label, and then restrict the external tensor product to the allowed pairs. Such an extension restricts to $S$ on the indicated truncation. Indeed restriction of a simple to any full subcategory is simple or zero, since generation from an object to any other object uses precisely their Hom space.

This representation on pairs is nonzero and simple. At any nonzero value the two endomorphism algebras act by full matrix algebras, by simplicity and the density theorem over an algebraically closed field. From a nonzero pure tensor at one pair, the tensor products of the two Hom spaces then generate all other values. Its pullback is simple by fullness and surjectivity on objects. The first nonzero bidegree of that pullback is the sum of the first nonzero bidegrees of $S,T$. Indeed these simultaneous minima occur at an allowed pair. At that size the dot spectra of each orientation concatenate by the word-idempotent assertion in Lemma~\ref{lem:erase}. They identify exactly the combined label.

Now a central idempotent on the source descends to one on this target. For each pair take the image of its value on a chosen preimage. Fullness lifts the identity between any two such choices, proving independence, and lifts every morphism for naturality. Restrict the resulting family to pairs $(X,Y)$ with $X$ in the selected truncation. At each such pair its value lies in
\[
 Z(\End X)\otimes Z(\End Y),
\]
by commuting with both tensor factors. Applying the central character of $T(Y)$ in the second factor gives a natural central idempotent on the selected truncation. On every $S$ its scalar is exactly that on the combined simple, as is seen at a shortest $X$ where $S(X)\ne0$. By Lemma~\ref{lem:one} this scalar is constant for fixed $C_d$. Therefore no central idempotent separates the stated labels.
\end{proof}

\section{Specialization and the finite graph}\label{sec:descent}

\begin{lem}\label{lem:galois}
Let $F$ be any field with algebraic closure $\overline F$ and
$G_F=\operatorname{Aut}(\overline F/F)$. For a finite-dimensional
$F$-algebra $T$ the central idempotents of $T$ are exactly the
$G_F$-fixed central idempotents of $\overline F\otimes_F T$.
The assertion holds objectwise for natural central families in
an $F$-linear category with finite-dimensional endomorphism
algebras.
\end{lem}
\begin{proof}
The centre commutes with extension of the field because it is
the kernel of the commutators with a basis. Write a fixed
central idempotent $e$ in an $F$-basis of $Z(T)$. All
coefficients lie in the fixed field, which is the purely
inseparable closure of $F$ in $\overline F$. Indeed any two
conjugates over $F$ are related by an automorphism of the
algebraic closure. An algebraic element with just one conjugate
is purely inseparable, or belongs to $F$ in characteristic zero.
In positive characteristic choose $p^d$ clearing the
inseparability of all the coefficients. Then $e=e^{p^d}$ lies
in $Z(T)$ by the Frobenius identity in that commutative ring.
This proves the assertion for one algebra. The descended
elements are natural since all the required identities hold
after the faithful scalar extension.
\end{proof}

We include the descent argument so that the identification of generic vertices with possibly many modular labels is explicit. Let $D=k$ if $p=0$, and let $D=W(k)$, the Witt ring, otherwise. In the latter case $D$ is a complete discrete valuation ring of characteristic zero with uniformizer $p$ and residue field $k$, since $k$ is perfect. Choose lifts $\widetilde u_j,\widetilde v_h$ in $D$, and put
\[
 R=D[[X_1,\ldots,X_\ell,Y_1,\ldots,Y_\ell]],\qquad
 U_j=\widetilde u_j+X_j,\quad V_h=\widetilde v_h+Y_h.
\]
Let $\mathcal A$ be the finite truncation algebra over $R$ at these parameters. It is finite free by the basis theorem. Write $K$ for the fraction field. All the generic charges lie in distinct integral cosets. Thus Lemma~\ref{lem:separate} gives different blocks for different vertices over an algebraic closure of $K$. Write $b_\lambda$ for these block idempotents. They are already defined over $K$. Indeed all through Hecke characters are defined over $K$ and the labels are individually fixed by the absolute Galois group. Uniqueness of a block idempotent with its actions on simples fixes $b_\lambda$, and $K$ has characteristic zero.

For a specialization to a field $F$ use an algebraic closure of $F$ to define the partition $\Pi_F$ of the same vertex set by the blocks of the truncation, assigning labels via \eqref{eq:stratum}. This is well-defined by the (H) linkage above.

\begin{lem}\label{lem:comparison}
Suppose $O$ is either $R$ or the completion of $R_{\mathfrak q}$ at a height-one prime. Let $F$ be its residue field. For a subset $J$ of the vertices set $b_J=\sum_{\lambda\in J}b_\lambda$. Inside the algebra over the fraction field of $O$ one has
\[
 b_J\in\mathcal A\otimes_R O
 \quad\Longleftrightarrow\quad
 J\text{ is a union of parts of }\Pi_F.
\]
\end{lem}
\begin{proof}
First, central idempotents of a finite free algebra over a complete local ring correspond bijectively to those of its reduction. An idempotent lifts by iterating $x\mapsto3x^2-2x^3$ from any lift, since the error $x^2-x$ is squared up to a polynomial factor. For a lift $e$ of a central idempotent the two off-diagonal summands $eA(1-e)$ and $(1-e)Ae$ reduce to zero, hence vanish by Nakayama's lemma. The lift is central. Two central lifts coincide, since the products of one with the complement of the other are idempotents reducing to zero and so vanish.

Next every central idempotent over $\overline F$ determined by a
union of parts of $\Pi_F$ descends to $F$. All charges in the
residue field under consideration are already in $F$. Conjugation
preserves the shortest bidegree of a geometric simple and the
two multisets of residues there. The conjugate simple thus belongs
to the same block by (H). Each geometric block idempotent
is fixed and descends by Lemma~\ref{lem:galois}. This argument
also covers imperfect residue fields.

Finally, the generic and special values of a lifted central idempotent agree at each vertex. For each Hecke quotient, Brundan's theorem \cite[Theorem 1]{Bru} over the coefficient ring writes the image as a polynomial in symmetric functions of the commuting generators on each side. Here one uses $Z(H\otimes H')=Z(H)\otimes Z(H')$ for these free algebras with free centres. Indeed commuting first with $H$ gives $Z(H)\otimes H'$ by expansion in a basis of $H'$, and then one expands in a basis of $Z(H)$. The scalar on a generic label is the value of that polynomial on its two multisets, with downward Hecke eigenvalues negated to obtain $M$. Reduction evaluates the same polynomial at the reduced multisets. Since the generic value is zero or one, the scalar is preserved.

It follows that every integral $b_J$ reduces to the indicated union of blocks. Conversely, for such a union descend its projector to $F$ and lift over $O$. Its generic action is the indicator of $J$ by the scalar comparison, so it equals $b_J$. The generic block description remains valid after extending the fraction field by the same separation argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fin}]
The regular local ring $R$ is normal, so it is the intersection of its height-one localizations in $K$. Membership in each discrete valuation ring is unchanged by testing in its completion. Apply this coefficientwise in the free basis of $\mathcal A$. By Lemma~\ref{lem:comparison}, a subset $J$ is a union of special blocks if and only if it is a union of blocks over every height-one residue field. Equivalently the special partition is generated by the equivalences in these fibres.

Suppose first that in such a fibre no upward charge differs from a downward charge by an integer. By Lemma~\ref{lem:separate} the relations in that fibre are of type (H). They remain so at the closed point, since equality of the two multisets is a system of polynomial equalities on their elementary symmetric functions. This case includes the height-one ideal $(p)$ in mixed characteristic, because all variables remain independent there.

In the remaining case the prime contains $U_j-V_h-d$ for some integer $d$. This element must have constant term in the maximal ideal of $D$. It generates a height-one prime by eliminating $X_j$ in the complete power series ring, so the given prime equals $(U_j-V_h-d)$. Its residue field has characteristic zero. Apart from this pair all charges are in separate integral cosets, by the remaining independent variables. Thus Proposition~\ref{prop:single} says precisely that the relations in this fibre are of type (B). Conversely, every choice of $j,h,d$ in (B) gives this prime, so every such edge is forced. Every closed-point (H) edge is forced directly by \eqref{eq:stratum}. This proves that the generated partition is exactly that of the graph. Lemma~\ref{lem:corner} transfers it to $B_{r,s}$.
\end{proof}

\begin{example}\label{ex:mod}
Take $p=5$, $\ell=1$, $u_1=v_1=0$ and $(r,s)=(2,4)$. The two vertices
\[
 ((2),(1^4)),\qquad ((1^2),(4))
\]
both have $w=-[2]-[3]$ in the residue group. They are isolated in this finite graph. In these two sizes the distinct partitions have distinct residue multisets, as is seen by listing the partitions of $2$ and $4$. For the first vertex every change of its upward partition loses the box of content $1$. Any change of its downward partition loses the bottom box of content $-3$, and the excess boxes of the downward column form a bottom segment. If the upward change loses only content $1$, balance would have to match it to the only lost downward content $-3$. If both upward boxes are lost, the two lost downward contents are $-2,-3$. Neither case matches modulo $5$ under the sign convention in \eqref{eq:bal}. The second vertex follows by transposing both partitions and replacing $d$ by $-d$. Theorem~\ref{thm:cat} links the two labels after the size restriction is removed.
\end{example}

\section{Removing the rank bound}\label{sec:stable}

Use the same moves on all pairs of multipartitions. Any finite chain lies in one finite truncation since the difference of bidegrees is fixed. Consequently every central idempotent of the full category acts by the same scalar along each chain, by restriction to that truncation and Theorem~\ref{thm:fin}. We show that the graph without a bound connects every fibre of $w$.

Work in one coset of $\Z1_k$ at a time, fixing an origin there. Transpose every downward partition. Then both types of rows count boxes by an integer charge $b$ plus the ordinary content, interpreted modulo $p$ in positive characteristic. We use $+$ and $-$ on the rows only to record their signs in $w$. A row with partition $\alpha$ is encoded by the occupied positions
\[
 D_b(\alpha)=\{b+\alpha_a-a:a\geq1\}\subset\Z .
\]
The empty partition occupies the positions $t<b$. A finite change preserving the number of occupied positions in a large window gives another partition of the same charge. Indeed the decreasing enumeration $t_a$ has tail $b-a$, and $t_a-b+a$ is weakly decreasing and eventually zero.

Let $F_t$ be the exact number of boxes of charged content $t$ in this row. Then
\begin{equation}\label{eq:diff}
 \mathbf1_{D_b(\alpha)}(t)-\mathbf1_{t<b}=F_t-F_{t+1}.
\end{equation}
Adding a box of charged content $t$ moves one bead from $t-1$ to $t$, proving the formula from the empty row. In particular moving an occupied position $a$ to a vacant position $c>a$ increases the content vector by one at $a+1,\dots,c$, by telescoping \eqref{eq:diff} from $+\infty$. This holds even with occupied positions strictly between $a$ and $c$.

\begin{lem}\label{lem:zero}
In characteristic zero the unrestricted graph is connected on each fibre of $w$.
\end{lem}
\begin{proof}
For two labels with common $w$, take a finite interval in the chosen coset outside which all rows coincide with their empty rows. Form a binary matrix whose rows are the occupation indicators for $+$ and their complements for $-$. It has the same row sums at both labels. Equation \eqref{eq:diff} and equality of signed content vectors give the same column sums too.

Two binary matrices with the same margins are connected by switches exchanging the two diagonals of a two-by-two permutation matrix. For completeness, direct the differing entries from row to column for a $1$ in the first matrix and in the reverse direction for a $0$. Equal margins give equal in- and out-degrees, so the difference decomposes into directed simple cycles. Reversing the bits on each of these alternating cycles suffices. For a cycle longer than four, choose a chord joining a row to a nonadjacent column. Its bit has one of two values, so on precisely one of the two paths it closes an alternating cycle. Flip that shorter cycle first, and the chord now closes an alternating cycle on the other path. Flipping this second shorter cycle restores the chord. Induction on length proves the switch assertion.

A switch between rows of the same sign preserves their aggregate content vector by \eqref{eq:diff}, hence is an (H) move. Between opposite signs, undoing the complement makes the two beads move in the same direction between the same positions. Their exact content changes agree, which is (B) with $d$ the difference of their charges. Every intermediate row still encodes a partition, as its number of beads is unchanged. Performing the switches in each coset proves the claim.
\end{proof}

\begin{lem}\label{lem:positive}
In characteristic $p>0$ the unrestricted graph is connected on each fibre of $w$.
\end{lem}
\begin{proof}
In a coset with only one sign, equality of $w$ gives an (H) move. In a coset with both signs, fix one row of each sign. Positions in either row are regarded as integers, with their residues taken modulo $p$. A simultaneous move in these two rows from occupied positions of the same residue through the same positive distance to vacant positions is a (B) move. Indeed one may translate all positions and the charge of the second row by a multiple of $p$ to align the starting positions exactly. Formula \eqref{eq:diff} gives matching exact intervals of new contents. The resulting charge difference is an allowed lift $d$ in \eqref{eq:bal}. The lift may be chosen anew at every step.

Write $\mathbf1$ for the all-ones vector on this coset. In each row choose the largest occupied position in the same specified residue class. It exists since all sufficiently negative positions are occupied. Moving these two positions forward by $p$ increases both $P$ and $M$ by $\mathbf1$. This can be repeated as often as desired.

Fix a target residue $i$. Start with the largest occupied positions of residue $i-1$ and repeat this simultaneous jump $N$ times, with $N$ large enough that the resulting positions exceed the original largest occupied positions in both rows. The next positions are then vacant. A simultaneous jump by one adds residue $i$ in both rows. We have thus increased $P$ and $M$ by $N\mathbf1+[i]$ for any chosen $i$, with no condition on the starting partitions.

For the two given labels, put $D=P'-P=M'-M$ on the coset. Apply this last construction to the first label $D_i$ times for every $D_i>0$, and to the second $-D_i$ times for every $D_i<0$. At the end both differences are a common integral multiple of $\mathbf1$. The repeated jumps by $p$ on the smaller side remove that difference. After all cosets have been treated the two resulting labels have identical separate vectors, so they are linked by (H). Reversing the second sequence gives the desired path.
\end{proof}

\subsection{A bound for witnessing linkage}
The preceding arguments give an explicit rank at which one can
test the unrestricted relation. The bound concerns the two
input labels. It is not a uniform stabilization assertion for
all new labels at that rank.

\begin{prop}\label{prop:bound}
Let $N$ bound the total number of boxes of each of $\lambda,\mu$
and suppose both have the same difference $e$ of bidegrees.
In characteristic zero denote by $l_C$ the number of rows
(components of either sign) in a charge coset $C$.
Let $w_C$ be the largest integer charge in $C$ minus the
smallest. Set
\[
 H=\sum_C l_C\left\lfloor\frac{(2N+w_C)^2}{4}\right\rfloor .
\]
In characteristic $p>0$ put
\[
 L=\sum_i|P_i(\lambda)-P_i(\mu)|,\qquad B=N+L,
 \qquad H=2N+2L\big((3B+1)p+1\big).
\]
With $r=H+\max(e,0)$ and $s=H+\max(-e,0)$, the labels
are connected in $\gr_{r,s}$ exactly when their signed
vectors agree.
\end{prop}
\begin{proof}
Necessity follows from either edge definition. Assume equality.
In characteristic zero a row of charge $b$ and size at most
$N$ agrees with its empty row outside
$[b-N,b+N-1]$. Use the interval from $\min b-N$ to
$\max b+N-1$ in that coset, of length $W=2N+w_C$.
Each row has a fixed number $q$ of beads there. In the empty
row they occupy the first $q$ places. At every intermediate
stage the sum of displacements from those places is the size
of the partition, by the decreasing enumeration. This sum is
at most $q(W-q)\le\lfloor W^2/4\rfloor$. The switches of
Lemma~\ref{lem:zero} therefore never exceed the claimed bound.

In positive characteristic we refine the construction of
Lemma~\ref{lem:positive}. There are $L$ corrections by a
single residue, spread over the two labels. At the start of
each such correction, every participating row has at most
$B$ holes below its empty-row boundary $b$ and at most $B$
beads at positions $\ge b$. Initially each count is at most
$N$. One correction, including all preparatory jumps, moves
just one bead in each of two rows and increases either count
by at most one.

For a desired residue $i$, the largest bead of residue $i-1$
is at least $b-p(B+1)$ in each selected row. Indeed the
interval of length $p(B+1)$ just below $b$ contains $B+1$
positions of that residue. Starting with these two beads,
make $B+1$ simultaneous jumps of length $p$. Both beads are
then at or above their respective boundaries. Consider the
next position in each row after $t$ further jumps of length
$p$, for $0\le t\le 2B$. These candidate positions have
residue $i$, so none is changed by the jumps. At most $2B$
of the $2B+1$ choices are obstructed in at least one row.
Choose a free pair and make the final unit jump. Each
correction thus adds at most $(3B+1)p+1$ boxes per sign.

After all corrections the two labels together have total
size at most $H$. In each coset the final adjustment by
whole cycles only increases the smaller total to the larger
of the two totals there. Consequently neither final label has
size exceeding $H$. All earlier additions were monotone.
Reversing the second path also respects the bound. Each label
on the resulting path has bidegree difference $e$ and both
coordinates within the prescribed limits.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cat}]
A natural endomorphism of the identity on either module category is a central family on words. Indeed evaluation on representable modules gives the family by Yoneda, and the maps from representables to arbitrary modules determine the action. The representables are locally finite-dimensional by the basis theorem. Conversely such a family acts objectwise on modules. Lemma~\ref{lem:separate} gives the degree projectors, and Lemmas~\ref{lem:zero} and \ref{lem:positive} show that no central idempotent separates simples of the same degree. There are no nonzero idempotent summands with no simple. Such a summand is detected on some word and hence on a finite truncation where it acts on a simple. That simple extends by its shortest label to a simple of the full category, on which the action remains nonzero. The degree projectors give a decomposition since at each word only finitely many simultaneous dot characters occur. This proves the block statements.

For complete reducibility, sufficiency is \cite[Corollary 3.17]{GRS}. We give the converse, which is raised just after that corollary. Semisimplicity of either module category implies semisimplicity of each endomorphism algebra of a word. Indeed each representable would be a direct sum of simples, necessarily finite since its endomorphism space is finite-dimensional. If $p>0$, the algebra on $p$ upward strands has a quotient $k\mathfrak S_p$ by specializing the first polynomial generator to $u_1$. This quotient is not semisimple.

In characteristic zero, suppose two same-side Hecke charges differ by $d\geq0$ after ordering. In the downward case use charges $-v_h$. A row of $d+1$ boxes in the lower-charge component has the same multiset as a row of $d$ there and one box in the higher-charge component. Brundan's theorem \cite[Theorem 1 and Lemma 4.2]{Bru} gives a centre of dimension the number of multipartitions but strictly fewer central characters. This rules out semisimplicity of the single-orientation algebra. Finally, if $u_j-v_h=d\in\Z$, the empty label and the pair of columns of size $d+1$ in components $j,h$ have equal $w$ for $d\geq0$. For $d<0$ use two rows of size $1-d$. These are distinct simple labels at different bidegrees in the same block. In a semisimple module category distinct simples are separated by their isotypic projectors, a contradiction.
\end{proof}

\section{Descent to arbitrary fields}\label{sec:descentfields}
Let $F$ be any field. Use monic polynomials $f,g\in F[z]$
of the same positive degree in the presentation of
Section~\ref{sec:pre}. List their roots with multiplicity over
$\overline F$. The group $G_F$ acts on the geometric block
labels by acting on the roots and residues.

\begin{thm}\label{thm:general}
The blocks of the finite algebra and of the full module
categories over $F$ are indexed respectively by the $G_F$-orbits
of the connected components of $\gr_{r,s}$ and by the
$G_F$-orbits of the realized signed vectors. The action is
trivial for split $f,g$. The module categories are completely
reducible exactly when $\operatorname{char}F=0$ and all roots
in the two lists together belong to distinct integral cosets
in $\overline F$.
\end{thm}
\begin{proof}
The presentation and the diagram bases commute with the
extension to $\overline F$. By Lemma~\ref{lem:galois} central
idempotents over $F$ correspond to invariant subsets of the
geometric blocks. For the full module categories use the
description by natural families on words from the proof of
Theorem~\ref{thm:cat}. At each word only finitely many block
projectors are nonzero, so every subset gives a family by
objectwise summation. The minimal nonempty invariant subsets
are precisely the orbits. The action agrees with the one
stated, since all defining eigenvalues and Hecke central
characters are conjugated with the scalars. Numbering the
copies of a repeated root differently gives (H)-equivalent
labels and hence makes no difference.

For an individual simple, take a nonzero value at a word.
It is simple over the endomorphism algebra there and has finite
dimension. After scalar extension take any simple constituent
of that value. Its geometric block for this word determines a
full-category signed vector by the finite graph. Indeed a
signed projector on that word is the sum of all its finite
block projectors with that vector. The orbit sum acting on
the constituent acts nontrivially on the original simple and
therefore by the identity. This also shows independence of the
word and constituent when computing the full-category orbit.
For a single finite algebra one simply keeps the orbit of the
finite block.

For complete reducibility in positive characteristic $p$,
choose an irreducible factor $h$ of $f$ over $F$ and put
$E=F[z]/(h)$. The upward algebra on $p$ strands surjects
onto $E\mathfrak S_p$ by sending $L_1$ to the image of $z$
and the crossings to adjacent transpositions. The relations
hold since $L_1$ specializes to a scalar in $E$, and these
images generate the target over $F$. The sum of the group
elements spans over $E$ a nonzero square-zero ideal, so this
quotient is not semisimple.

In characteristic zero every finite-dimensional semisimple
$F$-algebra remains semisimple over $\overline F$ by
separability. If a charge coincidence occurs modulo $\Z$,
the preceding proof gives a nonsemisimple finite truncation
over $\overline F$. In the opposite-sign case use the two
labels exhibited there, which already have an edge (B)
at bidegree $(|d|+1,|d|+1)$. The truncation algebra over
$F$ cannot be semisimple. It is the opposite endomorphism
algebra of a finite sum of representables, precluding
complete reducibility.

Conversely suppose the geometric criterion holds. For a
representable $P=\Hom(W,-)$ and a submodule $N$, the
inclusion $N\to P$ has a retraction after extending scalars.
A morphism $P\to N$ is determined by an element of $N(W)$
by Yoneda. The retraction conditions are linear equations over
$F$ in these finitely many coordinates, and any such system
having a solution over $\overline F$ has one over $F$. Indeed
a basis of its augmented rows gives a finite equivalent system.
Thus every submodule of every representable splits. All modules
are quotients of sums of representables, hence are semisimple.
This includes the locally finite-dimensional modules.
\end{proof}

\end{document}